\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\author{Aafi Khan Malek\\\small Independent researcher}
\date{17 December 2026}
\title{The first integer requiring $n$ decimal repdigits}
\hypersetup{pdftitle={The first integer requiring n decimal repdigits},
 pdfauthor={Aafi Khan Malek},pdfkeywords={repdigits, additive number theory, OEIS A336748, Lean}}
\begin{document}
\maketitle

\begin{abstract}
We prove Gilbert Komin's conjecture for OEIS A336748. For every
$n\ge5$, the least integer whose shortest sum of positive decimal
repdigits has length $n$ is $(10^{n-1}-3n-3328)/3$. The main step
constructs a shorter sum for every smaller integer. We normalize
a greedy expansion and then split repunits in consecutive columns
to remove the resulting excess. A digit-sum argument excludes
shorter sums at the threshold. Lean 4 checks both directions.
\end{abstract}

\section{The threshold}

A decimal repdigit is a positive integer whose decimal digits are all
equal. Let $r(N)$ be the least number of repdigits summing to $N$,
allowing repetitions and taking $r(0)=0$. Since 1 is a repdigit, every
nonnegative integer has such a representation. Falcon Shapiro's
sequence A336748~\cite{oeis} asks for the first occurrence of each value
of $r$. For example,
\[
 2219=1111+999+99+9+1.
\]
Four summands suffice for every smaller integer but do not suffice for
2219. The following theorem gives the general threshold.

\begin{theorem}[Komin's conjecture~\cite{komin}]\label{main}
For every integer $n\ge5$, put
\[
 B=\frac{10^{n-1}-3n-3328}{3}.
\]
Then $r(B)=n$, and $r(N)\le n-1$ for every integer $0\le N<B$.
\end{theorem}

Puckett~\cite{puckett} proved the obstruction $r(B)\ge n$ for $n\ge6$
and cited the computed value at five. The remaining question was
how to cover the entire interval below $B$. Sections~2 and~3 give a
construction. Section~4 adapts the obstruction to include $n=5$.

Write $\ell=n-1$ and let $R_j=(10^j-1)/9$. We use the identities
\begin{equation}\label{basic}
 R_{j+1}=10R_j+1,\qquad B=3R_\ell-\ell-1110 .
\end{equation}
Column $j$ collects all summands of length $j$. A coefficient $d\ge0$
in that column represents $dR_j$ and costs $\lceil d/9\rceil$ summands,
by grouping the units of $d$ into nines and a possible remainder.

\newpage
\section{Covering the interval below the threshold}

Fix $0\le N<B$. Divide greedily by $R_\ell,R_{\ell-1},\ldots,R_1$.
Before the division by $R_j$ the remainder is less than $R_{j+1}$.
By~\eqref{basic} the quotient is at most ten, and a quotient of ten
leaves zero remainder. Thus at most one column costs two summands.
If any column is empty, or if no quotient is ten, we have used at
most $\ell$ summands.

\begin{lemma}\label{norm}
In the only remaining case there are integers $1\le s<\ell$ and
$1\le d_i\le9$ such that
\begin{equation}\label{row}
 N+s=\sum_{i=s+1}^{\ell} d_iR_i,\qquad d_\ell\in\{1,2\}.
\end{equation}
\end{lemma}
\begin{proof}
All columns are occupied, so the ten must occur at length one.
Replace $10R_1$ by $R_2$, increasing the total by one. If the next
coefficient has now become ten, repeat the replacement one column
higher. After $s$ replacements the lowest $s$ columns are empty.
Reaching column $\ell+1$ would give $N+\ell=R_{\ell+1}$, which
contradicts $N<B$. The process therefore stops with
$1\le s<\ell$ and all remaining coefficients between one and nine.
Since $N+s<3R_\ell$, the top coefficient is at most two.
\end{proof}

\subsection*{Splitting the leading coefficient}

The normalized sum uses $\ell-s$ terms. We must reduce its value by
$s$ while using at most $s$ additional terms. Splitting $u$ units at
length $j$ replaces $uR_j$ by $10uR_{j-1}$, a decrease of $u$.
Start at the top and move down one column per step. For
$b=d_\ell$ use the following successive amounts.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$b$ & Condition & Amounts split in descending columns\\
\midrule
1 & Any $s$ & $s$ copies of 1\\
2 & $s$ even & $s/2$ copies of 2\\
2 & $s\ge5$ odd & $(s-3)/2$ copies of 2 followed by 3\\
\bottomrule
\end{tabular}
\end{center}
Each row begins with $b$ and sums to $s$. There are at most
$s\le\ell-1$ splits, so the last one takes place at length at least two.

The first split frees the leading slot. If a column receives $10u$
units and passes on a split of size $v$, its coefficient changes from
$d$ to $d+10u-v$, taking $d=0$ in an empty column. At intermediate
steps $u\le v\le3$, so $0\le10u-v\le9u$. At most $u$ extra terms
suffice. In the last receiving column $v=0$, and $10u\le9(u+1)$.
The one additional slot here is paid for by the freed leading slot.
Thus the net cost increase is at most $s$.

\paragraph{Example.}
For $\ell=7$ and $N=2666661$, normalization gives
$N+5=2R_7+4R_6$. Splitting first two and then three units yields
\[
 N+5=2R_7+4R_6,\qquad N+3=24R_6,\qquad N=21R_6+30R_5.
\]
The last expression costs three terms at length six and four at length
five. The two cases missing from the table require a different move.

\newpage
\section{The two exceptional deficits}

It remains to treat $b=2$ with $s=1$ or $s=3$. There must be some
$i$ with $s<i<\ell$ and $d_i\le8$. Indeed, if all intervening
coefficients were nine, the identity $9R_i=R_{i+1}-R_i-1$ would give
\[
 N=2R_\ell+\sum_{i=s+1}^{\ell-1}9R_i-s
   =3R_\ell-R_{s+1}-(\ell-1)\ge B,
\]
since $R_{s+1}\le R_4=1111$. This argument includes the empty sum.

\paragraph{Deficit one.}
Increase $d_i$ by ten and decrease $d_{i+1}$ by one.
The value decreases by one. Since $d_i+10\le18$, this costs at most
one extra term.

\paragraph{Deficit three with $i\le\ell-3$.}
Change the coefficients at positions $i,i+1,i+2,i+3$ by
$(10,9,9,-1)$, respectively. The change in value is
\[
 10R_i+9R_{i+1}+9R_{i+2}-R_{i+3}=-3.
\]
The first three coefficients are now at most 18 each. The fourth
was positive. We need at most three extra terms.

\paragraph{Deficit three near the top.}
If the smaller coefficient occurs at $\ell-2$ or $\ell-1$, use
\[
 2R_\ell-3=10R_{\ell-2}+19R_{\ell-1}.
\]
Delete the top column and add 10 and 19 to the two preceding
coefficients, respectively. For $\ell\ge6$ both columns were occupied.
If the lower coefficient was at most eight, the new costs are at most
two and four. If the upper was at most eight, they are at most three
and three. Either way, six terms replace three. For $\ell=5$ the lower
column was empty and the upper coefficient is at most eight, so the
new costs are at most two and three. For $\ell=4$ there is no such $i$.

\paragraph{Example.}
Take $\ell=5$ and $N=31107$. The greedy expansion
$2R_5+7R_4+9R_3+9R_2+10R_1$ costs six terms.
Normalizing gives $N+3=2R_5+8R_4$. The last replacement gives
\[
 N=27R_4+10R_3=9999+9999+9999+999+111.
\]
Thus five terms suffice.

We have proved $r(N)\le\ell$ throughout $0\le N<B$.
Applying this to $B-1$ and adjoining a single 1 gives $r(B)\le\ell+1$.
To finish Theorem~\ref{main} we must exclude a representation of $B$
with $\ell$ or fewer terms.

\newpage
\section{The obstruction at the threshold}

Suppose $B$ is a sum of at most $\ell$ repdigits. Pad the sum to
$\ell$ slots with zeros. For each term $dR_j$ count $d$ toward $C$ and
$d\,10^{j-1}$ toward $X$. Then $10X=9B+C$ and $C\le9\ell$.
By~\eqref{basic}, $9\ell-C=7+10t$ for some integer $t\ge0$, giving
\[
 X+t=1000(3\cdot10^{\ell-4}-1),\qquad C+10t=9\ell-7=A+27.
\]
Here $A=2+9(\ell-4)$ is the digit sum of the target on the right
of the first equality, a 2 followed by $\ell-4$ nines and three zeros.

\paragraph{Removing a digit.}
Reuse $X,C,t,A$ for the current state. When the last target digit
is $m$, remove the units column from $X$ and divide the remaining
terms by ten. Let $Z$ be their digit total and $v$ the outgoing
carry. Then
\[
 C+t=Z+m+10v,\qquad A-m\le Z+v,
\]
since carrying cannot increase a digit sum. If $t>0$ initially,
each of the three zeros forces a positive outgoing carry. Each such
carry costs at least nine units of digit sum, so $C+t\ge A+27$,
contradicting $C+10t=A+27$. Hence initially $t=0$.

\paragraph{Induction.}
With $k$ slots left, maintain $C+10t=A+27$ and $0\le9k-C\le7$.
The latter quantity is the unused capacity. Removing terms can only
decrease it. For $m=0$ or 9, the two column relations imply
$t+v\le3$. As $A\equiv2\pmod9$, the unused capacity is
$t-2$ modulo nine. This excludes $t=1$. If $t=2$, capacity is zero,
yet $Z=A-m+9-10v$ is one or two modulo nine since $v\le1$.
If $t=3$, capacity is one and $v=0$, yet $Z=A-m$ needs at least
seven units of unused capacity. Thus $t=0$ and $Z+10v=A-m+27$,
so both conditions pass to the shorter word. At the leading 2 we get
$X+t=2$ and $C+10t=29$, impossible since $C\le X$.
This proves Theorem~\ref{main}.\hfill\qedsymbol

\paragraph{Verification.}
In Lean 4.36.0, \texttt{Repdigits.komin}~\cite{lean} proves Theorem~\ref{main}
for lists of positive repdigits. An independent Python replay
computes the first eight thresholds. OpenAI Codex (GPT-6) assisted
with the search, construction, adaptation of the obstruction,
formalization, verification and writing.

\end{document}